\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.30in,textheight=9.10in,centering,
  headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{mathtools}
\usepackage{newtxmath}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{needspace}
\usepackage[hyphens]{url}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{183E5A}
\definecolor{jade}{HTML}{00645C}
\definecolor{rust}{HTML}{943E24}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=jade,urlcolor=ink,
  pdfauthor={Runtao Xie},
  pdftitle={A (3/2 + epsilon)-Approximation for Steiner Ring Augmentation},
  pdfsubject={Cut certificates, local search, and an asymptotically tight example},
  pdfkeywords={Steiner ring augmentation, edge connectivity, approximation algorithms}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,
  topsep=3pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calC}{\mathcal C}
\newcommand{\calI}{\mathcal I}
\newcommand{\calR}{\mathcal R}
\newcommand{\calP}{\mathcal P}
\newcommand{\calJ}{\mathcal J}
\newcommand{\cost}{\overline c}
\newcommand{\supp}{\sigma}
\newcommand{\loc}{\rho_F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DP}{\mathsf{DP}}
\newcommand{\din}{\delta^-}
\DeclareMathOperator{\drop}{drop}
\DeclareMathOperator{\hull}{span}
\DeclareMathOperator{\dep}{depth}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Bell}{Bell}
\DeclareMathOperator*{\argmax}{arg\,max}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\alg}{Algorithm~\ref{alg:search}}
\newcounter{algorithm}
\newcommand{\algtitle}[1]{\refstepcounter{algorithm}%
  \noindent\textbf{Algorithm \thealgorithm.\enspace #1}\par}
\tikzset{pt/.style={circle,draw=black!78,fill=white,inner sep=1pt,
  minimum size=5.6mm,font=\small},aux/.style={pt,dashed,draw=black!65},
  arr/.style={-{Stealth[length=1.65mm,width=1.45mm]},semithick},
  pathlink/.style={draw=ink,line width=1.05pt},
  spoke/.style={draw=jade,line width=1.05pt}}
\title[Steiner ring augmentation]{A \texorpdfstring{$(3/2+\eps)$}{(3/2 + epsilon)}-Approximation for\\
  Steiner Ring Augmentation}
\author{Runtao Xie}
\address{School of Mathematics and Statistics, Yunnan University, Kunming, China}
\email{xieruntao7@163.com}
\date{}

\begin{document}
\begin{abstract}
Given a ring and a terminal set $R$, Steiner ring augmentation asks
for a minimum-cost set of links that raises the edge connectivity
between each pair of terminals from two to three. Links may use vertices outside the ring.
We give a deterministic $(3/2+\eps)$-approximation for every fixed
$\eps>0$. This improves the $(1+\ln 2+\eps)$ guarantee for arbitrary
terminal sets and extends to Steiner connectivity augmentation from
two to three in general graphs. The algorithm maintains a directed
tree on the terminals. After each exchange, it merges cycles, opens
them at local roots, and suppresses nonterminals. A cut certificate
allows each paid link copy to support at most two arcs throughout
the exchange. The algorithm accepts at most $10(|R|-1)/\eps$ exchanges
for $|R|\ge2$ and rational $0<\eps\le1$. On a family of simple graphs
the initial solution admits no positive-gain exchange and its cost
ratio tends to $3/2$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A ring provides two edge-disjoint paths between every pair of its
vertices. Suppose that only a specified set of terminals requires a
third path. A new tree outside the ring may connect several ring
vertices at once, and its edges may serve many terminal cuts.
When a local exchange replaces part of such a tree, the algorithm
must determine which cuts the remaining links still cover.

Formally, let $G=(V,E\sqcup L)$ be an undirected multigraph.
The edges in $E$ form a ring $H=(U,E)$ on $U\subseteq V$.
We are given terminals $R\subseteq U$ and nonnegative rational costs
$c\colon L\to\mathbb Q_{\ge0}$ on the \emph{links}.
The \emph{Steiner ring augmentation problem} (SRAP) asks for a set
$S\subseteq L$ of minimum cost $c(S)=\sum_{e\in S}c(e)$ such that
every two distinct terminals have three edge-disjoint paths in
$(V,E\cup S)$. We write $\OPT$ for the optimal cost.

Hathcock and Zlatin~\cite{HZ24,HZ26} gave a
$(1+\ln 2+\eps)$-approximation for SRAP and a
$(3/2+\eps)$-approximation when every ring vertex is a terminal.
Their local search maintains a directed tree on the terminals.
With nonterminals on the ring, a feasible directed solution can have
a branching nonterminal whose removal increases the cost
\cite[Figure~8]{HZ26}. They asked whether the directed solutions
that arise during local search have enough structure to avoid this
obstruction \cite[Section~9.2]{HZ26}.

\begin{theorem}\label{thm:main}
For every fixed $\eps>0$, SRAP admits a deterministic polynomial-time
$(3/2+\eps)$-approximation. For rational $0<\eps\le1$ and $|R|\ge2$,
the algorithm performs at most $10(|R|-1)/\eps$ exchanges.
\end{theorem}

In the \emph{2-Steiner connectivity augmentation problem} (2-SCAP),
the initial graph already provides two edge-disjoint paths between
each pair of terminals. The goal is to raise this requirement to three.
The approximation-preserving reduction of Hathcock and Zlatin
\cite[Lemma~1]{HZ26} gives the following consequence.

\begin{corollary}\label{cor:scap}
For every fixed $\eps>0$, 2-SCAP admits a deterministic
polynomial-time $(3/2+\eps)$-approximation.
\end{corollary}

\subsection{The exchange argument}
An exchange starts with a rooted tree $F$ on the terminals.
Each newly purchased tree of links contributes a directed cycle on
its ring vertices. We delete the arcs of $F$ whose assigned cuts the
new trees cover. The remaining arcs and the new cycles have two
properties that allow us to restore the tree.

First, the old tree determines exactly where to attach each group of
intersecting cycles. We merge the cycles in the group and open the
resulting cycle at the attachment vertex. Only this terminal can now branch in the local tree. After pruning leaves and suppressing
nonterminals, we obtain a local tree. Its nonroot vertices are exactly
the heads of the arcs deleted for that group. Following parent arcs
through a local tree leads to a strict ancestor in $F$. This proves
that all the local trees can be attached simultaneously.

Second, each arc carries a set of paid link copies, its \emph{support}.
Whenever the arc enters a ring interval that contains a terminal and
excludes the root, its support crosses the corresponding cut under every
placement of the off-ring vertices. Such a support may be disconnected,
as illustrated
in Appendix~\ref{app:example}. We can shorten an arc while keeping its
support and splice arcs by taking the union of their supports. Each
old arc contributes to at most one new arc. Thus the number of arcs
supported by a given copy never increases, the property we need for
the harmonic potential.

\subsection{Tightness}
Our algorithm starts from a minimum-price terminal tree and gives
each initial arc its own copies of the links that realize its price.
The following result identifies the limiting ratio of this local
search. Section~\ref{sec:tight} also proves a stronger statement for
arbitrary changes of the supports that preserve the certificate and
do not increase the potential.

\begin{theorem}\label{thm:tight}
For every integer $t\ge5$, there is a simple SRAP instance with
$t$ terminals and $R\subsetneq U$ on which \alg{} returns its
initial solution at cost
\[
   \left(\frac32-\frac1t\right)\left(1-\frac1t\right)\OPT .
\]
This holds for every choice of root, incident cut edge, and
minimum-price initial tree. Even if the exchange may use any number
of trees of arbitrary size, its maximum gain is zero.
\end{theorem}

\subsection{Related work}
Jain's iterative rounding algorithm gives a factor of two for
survivable network design~\cite{Jain}.
Traub and Zenklusen developed local search and thin decompositions
for weighted tree and connectivity augmentation~\cite{TZtree,TZcap}.
Ravi, Zhang, and Zlatin used trees joining several base vertices in
Steiner tree augmentation~\cite{RZZ}. Hathcock and Zlatin extended
the decomposition and optimization results to hyperlinks on rings
\cite{HZ26}. We use their decomposition with weights that change
after each exchange. Our contribution is the normalization step
that permits repeated use of that decomposition for arbitrary
terminal sets. For weighted tree augmentation, Cohen-Addad et
al.~\cite{CDKS} obtained a randomized approximation ratio below
$1.49$ using a strengthened linear relaxation.

Appendix~\ref{app:checks} describes the partial Lean formalization
and finite checks. The \href{https://github.com/taozi7/steiner-ring-augmentation/tree/d3641c9aa45cfbb48ec04a0b550bdf498464fb86}{verification repository} includes the proofs and
instructions for replaying them.

\section{Ring cuts and deletable arcs}\label{sec:cuts}

For $|R|\le1$ the empty set is optimal. Otherwise fix a terminal
$r$ and an incident ring edge $e^\circ$. Feasibility can be tested by
computing a minimum $r$--$v$ cut in $(V,E\cup L)$ for each
$v\in R\setminus\{r\}$. We henceforth assume feasibility and put
$n=|V|$, $m=|U|$, $k=|R|$, and $N=k-1$.
The path $H-e^\circ$, starting at $r$, linearly orders $U$. All intervals
and shortenings use this order. For a nonempty $X\subseteq U$, write
$\hull(X)=[\min X,\max X]$. For any weight function $w$, we write
$w(X)=\sum_{x\in X}w(x)$.

\subsection{Ring cuts and hyperlinks}
Let $\calI$ consist of the nonempty intervals of $U\setminus\{r\}$.
Write $\calC=\{C\in\calI:C\cap R\ne\varnothing\}$ and call the
members of $\calC$ \emph{dangerous intervals}. A \emph{lift} of $C$
is any set $X\subseteq V$ with $X\cap U=C$.
Orient each terminal-separating cut by taking the shore that excludes
$r$. The cut has a positive even number of ring edges. It has exactly
two if and only if its shore is a lift of a dangerous interval.
By the edge version of Menger's theorem, the augmentation must cross
each such cut with at least one link.

A \emph{hyperlink} is a subset $A\subseteq U$ with $|A|\ge2$.
It \emph{covers} an interval $C$ if it meets both $C$ and $U\setminus C$.
A family covers $C$ if some member does. A \emph{realization} of $A$
is a tree of links whose ring vertices are exactly $A$. Its ring
vertices may be internal. Let $d(A)$ be the minimum cost of a realization,
with value $+\infty$ if none exists, and fix a minimum-cost tree $T_A$
when $d(A)$ is finite.

\begin{lemma}\label{lem:components}
A link set $S$ is feasible if and only if, for each $C\in\calC$,
some component of $(V,S)$ meets both $C$ and $U\setminus C$.
\end{lemma}
\begin{proof}
A path in such a component between the two sides crosses every
lift of $C$. Conversely, if there is no such component, the union
of the components meeting $C$ is a lift with no crossing link in $S$.
\end{proof}

Consequently, some optimum is a forest in which each nontrivial
component meets at least two ring vertices and every leaf lies on
the ring. We can take spanning trees, discard components meeting
the ring at most once, and prune off-ring leaves.

\subsection{The directed tree}
An arc $(u,v)$ with distinct endpoints in $U$ \emph{enters} $C$ if
$u\notin C$ and $v\in C$. An arc set is \emph{feasible} if it enters
every $C\in\calC$. Two arcs cross if their four endpoints alternate
in the ring order, irrespective of orientation.

Following Hathcock and Zlatin~\cite{HZ26}, we call an out-arborescence
$F$ on $R$ rooted at $r$ \emph{$R$-special} if no two arcs cross and
each vertex has at most one child on either side. We also call $F$
a \emph{special tree}. Write $p_F(v)$ for the parent of $v$ and
$a_v=(p_F(v),v)$ for its incoming arc. A vertex counts as its own
descendant. The arc $a_v$ is \emph{responsible} for $C\in\calC$ if it
is the first arc entering $C$ on the $r$--$v$ path in $F$.
Let $\calR_F(a_v)$ denote all such intervals.

\begin{lemma}[{\cite[Lemmas~11 and~12]{HZ26}}]\label{lem:ordered}
In a special tree, the descendants of a vertex form an interval
in terminal order. The least common ancestor of two terminals lies
between them, inclusively. Each dangerous interval has exactly one
responsible arc.
\end{lemma}
\begin{proof}
Suppose a terminal $x$ outside a subtree lies between two of its
vertices. The path between these vertices contains an edge with
endpoints $a<x<b$. The path from $r$ to $x$ avoids the subtree.
Its first edge entering $(a,b)$ crosses the edge with endpoints
$a,b$, a contradiction. In particular, the descendants of a left
child lie to the left of its parent, and symmetrically for a right
child. Two incomparable vertices lie in opposite child subtrees of
their least common ancestor. This proves the second assertion.

A path from the root to any terminal of $C$ gives a first entering arc.
If two such arcs had comparable heads, the higher arc would precede
the lower one. Otherwise their least common ancestor would lie in
$C$, so both paths would enter $C$ before reaching either head.
\end{proof}

Define the set of arcs that a family $Z$ can delete by
\begin{equation}\label{eq:drop}
  \drop_F(Z)=\{a\in F: Z\text{ covers every }C\in\calR_F(a)\}.
\end{equation}
The following description of this set will determine the roots of
the local trees. It restates the intersection-graph characterization
of \cite[Section~7]{HZ26} in terms of nested intervals.

\subsection{Local roots}
For $v\ne r$, let $I_v$ be the largest interval containing $v$ and
no terminal outside its subtree. Its boundaries are the nearest
nondescendant terminals on either side, excluded, or the ends of
the order when no such terminals exist. Set $I_r=U$.
Lemma~\ref{lem:ordered} implies that $I_v\cap R$ is exactly the set
of descendants of $v$. Descendant intervals are nested. For two
incomparable vertices the least common ancestor separates their
intervals. Thus for every nonempty $X\subseteq U$ there is a unique
deepest terminal
\begin{equation}\label{eq:rho}
   \loc(X)=\argmax_{v\in R:\,X\subseteq I_v}\dep_F(v).
\end{equation}
We call it the \emph{local root} of $X$. The definition also applies
when $X$ contains no terminal.

\begin{lemma}\label{lem:rho}
The local root depends only on the two extreme points of $X$.
If $X\cap R\ne\varnothing$, it belongs to $\hull(X)$ and is an
ancestor of all terminals in $X$. For a union $X=\bigcup_i X_i$ of
nonempty sets, let $w=\loc(X)$ and $w_i=\loc(X_i)$. Then
\begin{equation}\label{eq:bit}
 w\in X\quad\Longleftrightarrow\quad
   \text{some }i\text{ satisfies }w_i=w\text{ and }w_i\in X_i .
\end{equation}
\end{lemma}
\begin{proof}
Containment in any interval is determined by the extremes.
The ancestor assertion follows from $X\subseteq I_w$.
Suppose $X$ contains a terminal and $w<\min X$. The right child
$z$ of $w$ exists, and every terminal in $I_w$ to the right of $w$
descends from $z$. Hence the entire part of $I_w$ to the right of $w$
lies in $I_z$, contradicting maximal depth. The other side is symmetric.
Finally, each $w_i$ descends from $w$. If $w\in X_i$, then $w_i$ is
also an ancestor of $w$, so $w_i=w$. The converse is immediate.
\end{proof}

Two hyperlinks \emph{intersect} if they share a vertex or have four
distinct vertices that alternate between them in the ring order.
Let $\Gamma(Z)$ be the graph on $Z$ defined by this relation.
For each component $K$ put
\[
   U_K=\bigcup_{A\in K} A,\qquad B_K=U_K\cap R,\qquad w_K=\loc(U_K).
\]
The sets $U_K$ are pairwise disjoint. A local root can lie outside
its own set $U_K$.

\begin{lemma}[Deletion formula]\label{lem:drop}
For every $v\ne r$,
\begin{equation}\label{eq:responsible}
 \calR_F(a_v)=\{C\in\calC:v\in C\subseteq I_v\}.
\end{equation}
For every hyperlink family $Z$,
\begin{equation}\label{eq:blocks}
 \drop_F(Z)=
 \bigsqcup_{K\text{ component of }\Gamma(Z)}
      \{a_v:v\in B_K\setminus\{w_K\}\}.
\end{equation}
\end{lemma}
\begin{proof}
If $v\in C\subseteq I_v$, every strict ancestor of $v$ lies outside
$C$. Conversely, if $a_v$ is responsible, every root path to a terminal
of $C$ first enters through $a_v$ by Lemma~\ref{lem:ordered}.
All these terminals descend from $v$, proving~\eqref{eq:responsible}.

The singleton $\{v\}$ forces a hyperlink to contain $v$ if $a_v$
is deleted. Let $K$ be the component containing such a hyperlink.
If $U_K$ meets $U\setminus I_v$, follow an intersection path from
a hyperlink containing $v$ to one meeting $U\setminus I_v$.
Every interval in~\eqref{eq:responsible} is covered along this path.
Otherwise two consecutive hyperlinks would lie wholly on opposite
sides of an interval, which prevents intersection.

If $U_K\subseteq I_v$, take $J=\hull(U_K)$. No hyperlink covers $J$.
Indeed, the spans of the members of $K$ have connected union $J$.
If a hyperlink outside $K$ had a point in $J$ and a point outside,
its point in $J$ would either be shared with a member of $K$ or lie
strictly between two points of one member. In the latter case the
outside point completes an alternating quadruple. Both cases contradict
the choice of $K$. Thus $J$ is an uncovered interval assigned to $a_v$.
Since $v\in U_K$, the condition $U_K\subseteq I_v$ is equivalent to
$w_K=v$. This gives~\eqref{eq:blocks}.
\end{proof}

By~\eqref{eq:blocks}, we may discard any component with
$B_K=\varnothing$ as a whole. Removing a single terminal-free hyperlink
from another component can change the deletion set. In the order
$0<1<2<3<4$ with $F$ the chain $0\to1\to4$, the family
$\{\{1,2\},\{2,3\},\{3,4\}\}$ deletes $1\to4$.
Removing $\{2,3\}$ leaves the responsible interval $[3,4]$ uncovered.

\section{Normalizing an exchange}\label{sec:normalization}

The deletion formula specifies the incoming arcs to replace.
We show how to replace them while controlling the number of
arcs supported by each link. Throughout this section, parallel arcs
have distinct identities.

\subsection{Cut certificates}
A \emph{paid copy} $q$ represents one use of an input link $e(q)$
at cost $c_q=c(e(q))$. For a set $Q$ of copies, put
\[
 C(Q)=\sum_{q\in Q} c_q,\qquad
 S(Q)=\{e(q):q\in Q\}.
\]
Different copies can represent the same link, so $c(S(Q))\le C(Q)$.
We give each arc $a$ of a directed multigraph $D$ a support
$\supp(a)\subseteq Q$. The \emph{witnesses} of $q$ are the arcs in
$W_q(D)=\{a\in D:q\in\supp(a)\}$. We omit $D$ when it is clear.

\begin{definition}\label{def:cert}
The supports form a \emph{cut certificate} if, for every $C\in\calC$,
every lift $X$ of $C$, and every arc $a$ entering $C$,
\begin{equation}\label{eq:cert}
       \text{some }q\in\supp(a)\text{ satisfies }e(q)\in\delta_L(X).
\end{equation}
Here $\delta_L(X)$ consists of the links with exactly one endpoint in $X$.
\end{definition}

If $D$ is feasible and has a cut certificate, then $S(Q)$ is a
feasible augmentation. Indeed, for each lift one entering arc gives
a crossing link. Identifying copies of the same input link preserves
this property. A \emph{state} at the start or end of an iteration
consists of a special tree $F$, a copy set $Q$, and a cut certificate
with $1\le |W_q(F)|\le2$ for every $q\in Q$.

\subsection{Operations on supported arcs}
We allow three operations. We may delete an arc. We may
\emph{shorten} $(u,v)$ to $(x,v)$ for $x\in\hull(\{u,v\})\setminus\{v\}$,
keeping its support. Finally, we may \emph{splice} a directed walk
of distinct arc identities into an arc between its endpoints, giving
it the union of the supports along the walk. A closed walk can be
discarded. In a simultaneous operation, each input arc may contribute
to at most one output arc.

\begin{lemma}[Support propagation]\label{lem:propagation}
Let $D_0,\ldots,D_s$ be a sequence of such operations. A cut
certificate for $D_0$ propagates to every $D_i$. For each copy $q$,
the sequence $|W_q(D_i)|$ is nonincreasing. If $D_s$ is feasible,
then every $D_i$ is feasible.
\end{lemma}
\begin{proof}
Let $\Lambda_i(a)$ consist of the arcs of $D_i$ used to produce
$a\in D_{i+1}$. A retained or shortened arc has one predecessor.
For a splice the predecessors are the arcs of the walk.
The sets $\Lambda_i(a)$ are pairwise disjoint, and
\begin{align}
 \supp_{i+1}(a)&=\bigcup_{b\in\Lambda_i(a)}\supp_i(b),
       \label{eq:support}\\
 a\in\din_{D_{i+1}}(C)&\ \Longrightarrow\
       \Lambda_i(a)\cap\din_{D_i}(C)\ne\varnothing .
       \label{eq:back}
\end{align}
Here $\din_D(C)$ denotes the arcs entering $C$.
For a shortening, an interval containing $v$ and excluding $x$
also excludes $u$. For a splice, use the first arc of the walk
that enters $C$. This proves~\eqref{eq:back}.

Fix any lift $X$ of $C$. A predecessor in~\eqref{eq:back} supplies
a copy crossing $X$, and~\eqref{eq:support} keeps it in the new
support. Disjointness gives
\[
 |W_q(D_{i+1})|
 =\sum_{a\in D_{i+1}}\ind\{\Lambda_i(a)\cap W_q(D_i)\ne\varnothing\}
 \le |W_q(D_i)|.
\]
Finally, for each $C$, trace an entering arc of $D_s$ backwards
using~\eqref{eq:back}. This gives an entering arc at every step.
\end{proof}

In particular, disjoint sets of original arc identities support the
current arcs. They can be recovered by iterating the predecessor
relation. A copy may belong to two of these original supports.

\subsection{The exchange theorem}
For each $A\in Z$, make a fresh copy of every edge of a realization
of $A$. Traverse each edge once in each direction in an Euler tour.
Mark one occurrence of every vertex of $A$. Each segment between
successive marks, including the last and first, gives an arc whose
support consists of the copies traversed on that segment. Write
$K_A$ for the resulting directed cycle on $A$. For $|A|=2$, it
has two opposite arcs.

Each $K_A$ enters every interval covered by $A$. Its supports satisfy
\eqref{eq:cert}, since a walk with endpoints on opposite sides of
a cut crosses the cut. Each copy supports at most two arcs because
the tour uses its edge twice. These observations apply even if a
ring vertex is internal to the realization.

\Needspace{10\baselineskip}
\begin{theorem}[Joint normalization]\label{thm:normalize}
Let $(F,Q,\supp)$ be a state, and let $Z$ be any family of realized
hyperlinks. Use disjoint sets of fresh copies for their Euler tours.
With $P=\drop_F(Z)$, form
\begin{equation}\label{eq:exchange}
       D=(F\setminus P)\sqcup
                         \bigsqcup_{A\in Z}K_A .
\end{equation}
The arc set $D$ is feasible, has a cut certificate, and has at most
two witnesses per copy. In polynomial time one can transform $D$
into a special tree by deletions, shortenings, and splices.
Throughout the transformation, feasibility and the cut certificate
hold, and the witness count of each copy never increases. Removing
copies with no witnesses gives a new state.
\end{theorem}

The local roots, the components, and $P$ are computed once in $F$.
We keep their identities fixed during the exchange. We first build an arborescence from the cycles and the surviving arcs
of $F$. We then remove crossings and pairs of children on the same side.

\begin{lemma}[Merging cycles]\label{lem:merge}
Let two simple directed cycles have disjoint arc identities, and suppose
their vertex sets intersect as hyperlinks. The allowed operations can
merge them into a simple directed cycle on the union of their vertex sets.
\end{lemma}
\begin{proof}
If they share a vertex, start both tours there and concatenate them.
Mark one occurrence of each vertex and splice the segments between
successive marks. These segments partition the arc identities.

Suppose the vertex sets $S$ and $A$ are disjoint. Name them so that
$\min S<\min A$. This choice permits a local version of the
two shortenings in \cite[Lemma~7]{HZ26}.
Alternation gives a point of $S$ strictly inside $J=\hull(A)$,
and $\min S$ is outside $J$. Take an arc $(u,v)$ of the first
cycle leaving $J$. Now $A$ has points on both sides of the cut
defined by $\hull(\{u,v\})$. Choose an arc $(a,b)$ of the second
cycle leaving that interval. The tail $a$ lies strictly between $u$ and $v$ because the
two cycles are disjoint. The head $b$ is outside this interval and
belongs to $J$, whereas $v$ is outside $J$. The order is therefore either
\[
        v<a<u<b \qquad\text{or}\qquad b<u<a<v .
\]
Thus we can shorten $(u,v)$ to $(a,v)$ and $(a,b)$ to $(u,b)$.
These replacements join the two remaining directed paths into
one cycle. Each new arc inherits the support of the arc it shortens.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \begin{scope}
    \foreach \p/\lab in {0/v,1.42/a,2.84/u,4.26/b}
      \node[pt] (\lab) at (\p,0) {$\lab$};
    \draw[arr,dashed,ink] (u) to[bend right=43] (v);
    \draw[arr,dashed,rust] (a) to[bend left=43] (b);
    \draw[arr,very thick,ink] (a) to[bend left=38] (v);
    \draw[arr,very thick,rust] (u) to[bend right=38] (b);
    \node[font=\small] at (2.13,-1.26) {(a) Merging two cycles};
  \end{scope}
  \begin{scope}[xshift=7.0cm]
    \node[pt] (l) at (0,0) {$s$};
    \node[aux] (x) at (1.35,0) {$x$};
    \node[pt,fill=black!9] (w) at (2.7,0) {$w$};
    \node[pt] (h) at (4.26,0) {$t$};
    \draw[arr] (l) -- (x);
    \draw[arr,dashed,rust] (x) to[bend left=45] (h);
    \draw[arr,dashed,rust] (h) to[bend left=39] (l);
    \draw[arr,very thick,ink] (w) to[bend left=23] (h);
    \draw[arr,very thick,ink] (w) to[bend left=27] (l);
    \node[font=\small] at (2.13,-1.26) {(b) Opening at a local root};
  \end{scope}
\end{tikzpicture}
\caption{Dashed arcs are shortened to the heavy arcs. In (a) the
two new tails exchange places. In (b) the cycle $s\to x\to t\to s$
spans the terminal $w$. After the two shortenings, the nonterminal
$x$ is a leaf and can be pruned.}
\label{fig:merge}
\end{figure}

Within a component $K$ of $\Gamma(Z)$, add cycles in a traversal
of a spanning tree of $K$, visiting each parent before its children.
Each next hyperlink intersects the union already visited, since the
shared vertex or alternating quadruple persists. Lemma~\ref{lem:merge}
therefore yields a single cycle on $U_K$. Figure~\ref{fig:merge}
illustrates the merger and the next step.

\begin{lemma}[Opening a cycle]\label{lem:open}
If $B_K\ne\varnothing$, the merged cycle on $U_K$ can be transformed
into an out-arborescence $T_K$ on $B_K\cup\{w_K\}$ rooted at $w_K$.
\end{lemma}
\begin{proof}
Write $w=w_K$. Delete the arc entering $w$ if present.
For every remaining arc $(u,v)$ with $w$ strictly between its endpoints,
move its tail to $w$. If $w\notin U_K$, Lemma~\ref{lem:rho} puts $w$
strictly inside the span of the cycle, so some arc changes its tail.
Thus in either case the cycle is broken.

Every vertex other than $w$ has indegree one and outdegree at most
one. Following parent arcs backwards follows the original cycle until
it reaches $w$ or encounters a new tail at $w$. Hence the result is
an out-arborescence. Prune nonterminal leaves until none remain.
Every remaining nonterminal now has one entering and one leaving arc.
Splice each maximal path with terminal endpoints and nonterminal
interior. The paths are arc-disjoint and yield precisely the claimed tree.
\end{proof}

\begin{lemma}[Reattaching the local trees]\label{lem:glue}
The arc set
\begin{equation}\label{eq:glue}
 F^*=(F\setminus P)\sqcup
           \bigsqcup_{K:\,B_K\ne\varnothing} T_K
\end{equation}
is an out-arborescence on $R$ rooted at $r$.
\end{lemma}
\begin{proof}
Write $D_K=B_K\setminus\{w_K\}$. These sets are pairwise disjoint.
By~\eqref{eq:blocks}, precisely the vertices in $D_K$ lose their
incoming arcs to component $K$, and $T_K$ gives each one a new
incoming arc. All other nonroot terminals keep their old incoming
arcs. The root $r$ has indegree zero because $r\in B_K$ implies
$w_K=r$.

Start at any nonroot terminal and follow parent arcs in $F^*$.
Outside $\bigcup_K D_K$ a single step goes to the old parent.
From a vertex of $D_K$, follow the local parent arcs until reaching
$w_K$. By Lemma~\ref{lem:rho}, this is a strict ancestor of the
starting vertex in $F$. Thus every such segment decreases the old
depth. The decrease is needed only between segment endpoints.
The argument restarts at the end of a segment even when
$w_K$ belongs to $D_{K'}$ for another component $K'$. The walk
must reach $r$.
\end{proof}

\begin{lemma}[Shortening by depth]\label{lem:shorten}
Every out-arborescence on $R$ rooted at $r$ can be made special
by at most $N^2$ strict shortenings, each preserving the
out-arborescence.
\end{lemma}
\begin{proof}
Measure depths in the current tree. If $x$ lies strictly between
$u$ and $v$ and $\dep(x)\le\dep(v)$, replace $(u,v)$ by $(x,v)$.
Indeed, $x$ lies outside the subtree rooted at $v$, since every
proper descendant is deeper than $v$. Deleting $(u,v)$ leaves $x$
in the component of $r$, so reattachment preserves the tree.

If $(u,v)$ and $(a,b)$ cross, name them so that
$\dep(v)\ge\dep(b)$. Exactly one of $a,b$ lies strictly between
$u$ and $v$. Its depth is at most $\dep(b)$, so it can serve as
the new tail of $(u,v)$. If a vertex has two children on the same
side, use the nearer child as the new parent of the farther child.
The two children have equal depth.

Recompute depths after each move. Each shortening decreases the
sum of the arc lengths in terminal order by at least one. The
initial sum is at most $N^2$, and the absence of either kind of
conflict makes the tree special.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normalize}]
For each $C\in\calC$, either its responsible arc survives in $D$
or some $A\in Z$ covers $C$ and $K_A$ enters it. This proves
feasibility of $D$. The old supports and the Euler tours give the
certificate and the witness bound. Using fresh copies makes this
bound valid even when several realizations share input links.

Compute $\Gamma(Z)$ before discarding anything. Discard all cycles
of a component only if $B_K=\varnothing$. For every retained component
keep even the hyperlinks that contain no terminal. Merge the cycles within each component and open them as in Lemmas~\ref{lem:merge} and~\ref{lem:open}. The result is $F^*$
by Lemma~\ref{lem:glue}. Apply Lemma~\ref{lem:shorten}. The order
of the terminals is inherited from the ring, so every shortening
is legal on the original ring. A rooted tree on $R$ enters every
dangerous interval, as a root path to any terminal in the interval
must enter it. Lemma~\ref{lem:propagation} now gives feasibility
at every preceding step, as well as the certificate and the
nonincreasing witness counts.

The construction uses at most $|Z|$ cycle mergers, linear work per
cycle for opening and pruning, and at most $N^2$ final shortenings.
We need no enumeration of lifts. Compute $P$ from~\eqref{eq:blocks},
scan the arc lists, and take unions of the corresponding supports. A copy with no witnesses can be removed without
changing any support.
\end{proof}

\begin{example}[Shared local roots]\label{ex:shared}
Take $U=R=\{0,\ldots,5\}$ in the displayed order, $r=0$, and
\[
 F=\{(0,1),(1,3),(3,2),(3,5),(5,4)\}.
\]
The hyperlinks $\{2,5\}$ and $\{3,4\}$ form separate components,
both with local root $3$. Their local trees supply $(3,2),(3,5)$
and $(3,4)$, respectively. Reattachment leaves two right children
of $3$. Shortening $(3,5)$ to $(4,5)$ restores a special tree.
In the old tree $4$ was deeper than $5$. This illustrates the two
roles of depth. Lemma~\ref{lem:glue} compares the ends of a segment
in the old tree, whereas Lemma~\ref{lem:shorten} uses current depths.
\end{example}

\section{Initialization and the choice of exchanges}\label{sec:tools}

\subsection{Prices and initial supports}
We use the three completion steps of Hathcock and Zlatin
\cite[Definition~6 and Lemma~5]{HZ26} to assign a price $\kappa(u,v)$
to each ordered pair of distinct ring vertices.
First compute distances between ring vertices in $(V,L)$, allowing
intermediate ring vertices. Orient each finite pair both ways and
include all its shortenings at the same price, taking the minimum
when several choices coincide. Finally take directed shortest-path
distances on $U$. Unreachable pairs have infinite price.
Only this initialization uses the price table. Every subsequent
exchange pays for the actual links in its realizations.

The prices satisfy the directed triangle inequality, and shortening
cannot increase a price. To see the latter, let $x$ lie strictly
between $u$ and $v$ and consider a shortest directed path realizing
$\kappa(u,v)$ using arcs from the second step. If $x$ occurs on the path,
take the suffix starting there. Otherwise shorten the first arc
that passes over $x$ to start at $x$, then use the remaining suffix.
The second completion step already contains this shortening, and
the discarded prefix has nonnegative cost.

A finite price can be realized by at most $(m-1)(n-1)$ occurrences
of input links. Use a simple path in the last closure, and expand
each of its at most $m-1$ arcs to the simple link path from which
it was shortened. The resulting support certifies the priced arc.
Indeed, the link paths supply crossing links, and shortening and
splicing preserve the certificate by Lemma~\ref{lem:propagation}.

\begin{proposition}\label{prop:init}
A minimum-price special tree $F_0$ can be computed in $O(k^3)$
arithmetic operations after completion. Giving every link occurrence
in each price realization its own copy yields an initial state with
\begin{equation}\label{eq:init}
 |W_q|=1\quad(q\in Q_0),\qquad
 C(Q_0)=\sum_{a\in F_0}\kappa(a)\le 2\OPT,\qquad
 |Q_0|\le N(m-1)(n-1).
\end{equation}
\end{proposition}
\begin{proof}
For the price bound, take the ring vertex sets of the nontrivial
components of an optimal forest as in Lemma~\ref{lem:components}.
They cover all dangerous intervals. Every nonroot terminal is
touched by the singleton condition, and $U\setminus\{r\}$ forces
the root to be touched as well. All terminals belong to a single
intersection component. Otherwise a component meeting a terminal
and missing $r$ would have an uncovered dangerous span by the
argument in Lemma~\ref{lem:drop}.

The Euler cycles in the component containing $r$ have total price
at most $2\OPT$. Merge them by Lemma~\ref{lem:merge}, splice away
all nonterminals, and delete the arc entering $r$. This leaves a
directed path from $r$ visiting all terminals. Lemma~\ref{lem:shorten}
makes it special. The two closure properties ensure that none of
these operations increases total price. This recovers the bound of
\cite[Theorem~7]{HZ26}.

Write the terminals as $r=r_0<r_1<\cdots<r_{k-1}$.
Let $D(i,j\mid h)$ be the minimum price of an ordered subtree
on $r_i,\ldots,r_j$ including its incoming arc from $r_h$, where
$h=i-1$ or $h=j+1$ is a valid index. Empty intervals cost zero.
Then
\begin{equation}\label{eq:initialDP}
 D(i,j\mid h)=\min_{i\le a\le j}
 \bigl\{\kappa(r_h,r_a)+D(i,a-1\mid a)+D(a+1,j\mid a)\bigr\}.
\end{equation}
By Lemma~\ref{lem:ordered}, the two sides of the subtree root are
its left and right subtrees. Conversely, the two subtrees in this
recurrence lie in disjoint intervals. The incoming arc spans the
subtree on its side and crosses neither one. The resulting tree
is special. Hence $D(1,k-1\mid0)$ is the required minimum.
There are $O(k^2)$ entries, each with at most $k$ choices.
Backtracking and using private copies as above proves~\eqref{eq:init}.
\end{proof}

\subsection{A bounded-size comparison family}
For $\zeta>0$ set $\gamma=2^{\lceil1/\zeta\rceil}$ and form the family
\[
 \calA=\{A\subseteq U:2\le |A|\le\gamma,\ d(A)<\infty\}.
\]
Each member comes with a fixed tree $T_A$. The exchange cost is the
sum $d(Z)=\sum_{A\in Z}d(A)$, even if several trees use the same link.

\begin{proposition}\label{prop:restricted}
For fixed $\zeta$, the family $\calA$ and its realizations can be
computed in polynomial time. Some $O\subseteq\calA$ covers all
dangerous intervals and satisfies
\begin{equation}\label{eq:restricted}
                         d(O)\le(1+\zeta)\OPT .
\end{equation}
\end{proposition}
\begin{proof}
Split an optimal link forest at its ring vertices. This partitions
its edges into trees whose leaves are on the ring and whose internal
vertices are off the ring. For each tree $T$, apply the restricted
Steiner tree theorem of Borchers and Du~\cite{BD} in the metric
of $T$, with its leaves as terminals, as in \cite[Lemma~3]{HZ26}.
The resulting full components connect all the leaves, have at most
$\gamma$ terminals each, and have total cost at most
$(1+\zeta)c(T)$.

Expand each metric edge along $T$. A leaf of $T$ cannot be internal
to a simple path in $T$. Thus a component with terminal set $A$
expands to a connected subgraph using no ring vertex outside $A$.
Replacing it by $T_A$ can only reduce its individual cost. These
replacements preserve connectivity among the original leaves, so
every previously covered interval remains covered. Summing over all
trees and removing duplicate hyperlinks yields~\eqref{eq:restricted}.
For zero costs the same bound follows by adding $\delta>0$ to all
link costs and letting $\delta$ tend to zero. There are finitely many
families and realizations, so some family recurs along a sequence
tending to zero and its cost converges to the unperturbed cost.

For each candidate $A$, run the Dreyfus--Wagner dynamic program
\cite{DW} on the link graph induced by $A\cup(V\setminus U)$.
For completeness, let $D_x(B)$ denote the minimum cost of a tree
connecting $B\cup\{x\}$ for $\varnothing\ne B\subseteq A$.
Starting with $D_x(\{v\})=\dist(x,v)$, compute for $|B|\ge2$
\[
 D_x(B)=\min_y\left\{\dist(x,y)+
     \min_{\varnothing\ne B'\subsetneq B}
          \bigl(D_y(B')+D_y(B\setminus B')\bigr)\right\}.
\]
The first branch or first vertex of $B$ on an optimal tree from $x$
gives a split at $y$. Conversely the two subtrees and a path to $y$
give a connected realization after cycles are removed. This recurrence
allows zero and infinite distances. Taking $x\in A$ gives $d(A)=D_x(A)$.
For $p=|A|$, the computation takes
$O(|L|+n^3+3^p n+2^p n^2)$ operations, and backtracking gives $T_A$.
There are at most $\sum_{p=2}^{\min\{m,\gamma\}}\binom{m}{p}$ candidates.
\end{proof}

\subsection{Thin families}
A family of intervals is \emph{laminar} if any two are disjoint or
nested. A hyperlink family $Z$ is \emph{$\alpha$-thin} if some
inclusion-maximal laminar subfamily of $\calI$ has each of its
intervals covered by at most $\alpha$ members of $Z$.
Here $\calI$ includes intervals without terminals.

\begin{proposition}[Weighted thin decomposition]\label{prop:decomp}
Let $F$ be special, let $w$ be a nonnegative weight function on its
arcs, and let $O$ cover every dangerous interval. For $\eta>0$
put $\alpha=4\lceil1/\eta\rceil$. There is a partition $\calP$ of
$O$ into $\alpha$-thin families and a set $B\subseteq F$ with
\begin{equation}\label{eq:decomp}
 w(B)\le\eta w(F),\qquad
 F\setminus B\subseteq\bigcup_{Z\in\calP}\drop_F(Z).
\end{equation}
\end{proposition}
\begin{proof}
We give the dependency-path argument of Hathcock and Zlatin
\cite[Section~8]{HZ26} and Traub and Zenklusen~\cite{TZcap}
with explicit choices for ties. Only the final averaging step uses the weights.

\smallskip\noindent\emph{Partition into chains.}
Represent each hyperlink by its closed span. In a connected component
of the interval intersection graph of these spans, take a shortest
chain of overlapping spans from the leftmost point to the rightmost
point. Remove its hyperlinks and repeat on the remaining components.
Call each such chain a \emph{festoon}. For a festoon $X$, let $V_X$
be its set of ring vertices and $J_X=\hull(V_X)$.

Nonconsecutive spans in a chain are disjoint, since an overlap would
give a shortcut. Neither of two consecutive spans contains the other,
since we could then omit the smaller one, even at an end of the chain.
Their hyperlinks therefore share a point or alternate. Thus $X$ is
connected in $\Gamma(O)$, and at most two of its spans contain any
given point. A hyperlink covering an interval has a span containing
at least one endpoint of the interval. Hence at most four members
of $X$ cover any interval.

The span $J_X$ is the entire span of the component at the time of
removal. Later components lie inside it or are disjoint from it.
Order festoons by inclusion of their spans, placing the earlier
festoon above the later one in case of equality. Write $X\prec Y$
if $Y$ is above $X$. Say that two festoons touch if some hyperlink
of one intersects a hyperlink of the other. Touching festoons are
comparable, and for $X\prec Y$ we have
\[
          X\text{ and }Y\text{ touch}
          \quad\Longleftrightarrow\quad V_Y\cap J_X\ne\varnothing .
\]
The forward direction follows from the definition of intersection.
For the converse, equal spans give a shared endpoint. Otherwise
$Y$ also has a point outside $J_X$. By connectivity in $\Gamma(O)$
some member of $Y$ covers $J_X$. Its point in $J_X$ belongs to a
span of a member of $X$, giving a shared vertex or alternation.
In particular, any two higher neighbors of a festoon touch each other.

\smallskip\noindent\emph{Paths for the terminals.}
For each $v\in R\setminus\{r\}$, seek an ascending path of touching
festoons starting at one containing $v$ and ending at one with a
point outside $I_v$. Such a path exists. Indeed, $O$ deletes $a_v$,
so Lemma~\ref{lem:drop} gives a path without the order constraint.
A shortest such path has no internal minimum in the festoon order,
since its two neighbors would touch. If it ends with a descent,
the preceding span already reaches outside $I_v$ and one of its
endpoints lies outside $I_v$. This too contradicts shortest length.

Among ascending paths choose one with the lowest possible final
festoon, then minimize its length. The possible final festoons
are comparable because all their spans contain $v$. Reverse the
chosen path and call it $P_v$, directed downwards. The union of its
festoons deletes $a_v$ by the intersection-path argument in
Lemma~\ref{lem:drop}. For every edge of $P_v$ with head $X$,
\begin{equation}\label{eq:headspan}
                          v\in J_X\subseteq I_v .
\end{equation}
Indeed, $X$ lies below the first festoon of $P_v$, and an earlier
exit on the ascending path would have been preferable.

No festoon can be the head of edges of both $P_v$ and $P_u$ for
$u\ne v$. Otherwise~\eqref{eq:headspan} would give $u\in I_v$ and
$v\in I_u$, impossible for distinct terminals. Thus the paths
are edge-disjoint and their union is a directed forest, with
isolated festoons included.

\smallskip\noindent\emph{Cutting the forest.}
Put $q=\lceil1/\eta\rceil$. Label each nonempty edge path $P_v$
with zero if it starts at a forest root, and otherwise with one
plus the label on the edge entering its first vertex. Give every
edge of $P_v$ this label. This defines the labels from the roots
downwards. When a downward path switches from one $P_v$ to another,
it must take the first edge of the latter, by uniqueness of the
incoming edge. Thus the label increases by one at each switch.

Fix a residue $i$ modulo $q$ and erase the edges with that residue.
The remaining components partition $O$ by taking all hyperlinks of
their festoons. Each $a_v$ whose path lost no edge is deletable by
one part. This includes every one-vertex path. Each remaining
downward path uses edges of at most $q-1$ distinct paths $P_v$.

\smallskip\noindent\emph{Thinness.}
First consider $X\prec Y$ that touch and belong to one remaining
component. We claim that $Y$ is an ancestor of $X$ in this component.
Otherwise the path from $X$ up to the common ancestor of $X$ and
$Y$ skips over $Y$, using some edge $D\to E$ in reverse with
$E\prec Y\prec D$. Indeed, every span on this upward path contains
$J_X$, so all its festoons are comparable with $Y$.
Let $D\to E$ belong to $P_v$. Since $V_Y$ meets $J_X\subseteq J_E$,
$Y$ touches $E$. Minimality of the exit for $v$ gives
$J_Y\subseteq I_v$, since otherwise we could exit at $Y$ from $E$.
Also $Y$ has an incoming edge, say on $P_u$. Now
\[
         v\in J_E\subseteq J_Y\subseteq I_u,
              \qquad u\in J_Y\subseteq I_v .
\]
Thus $u=v$. This would put $Y$ strictly between two consecutive
vertices of the same descending path, a contradiction.

Fix one remaining component. The span of every festoon except its
root avoids $r$ by~\eqref{eq:headspan}. Extend these nonroot spans
to a maximal laminar subfamily of $\calI$. For an interval $C$ in
this family, call a festoon active if one of its hyperlinks covers
$C$. The span of each active nonroot festoon contains $C$ by
laminarity. If there is no such festoon, only the root can contribute,
giving at most four hyperlinks. Otherwise the root span also contains
$C$, since it contains every span in the component. Thus the active
festoons form a chain. Let $X$ be the lowest one.
Every other active festoon $Y$ has a vertex in $C\subseteq J_X$.
It therefore touches $X$ and is an ancestor of $X$ by the claim.
Assign $Y$ to the path $P_v$ containing its outgoing edge towards $X$.
No two such ancestors can be assigned to the same path. Indeed, if
$Y$ is above $Y'$ and both are assigned to $P_v$, let $E$ be the
child of $Y'$ towards $X$. Then $Y$ touches $E$ since $V_Y$ meets
$C\subseteq J_E$. The edge from $Y$ to $E$ would shorten $P_v$
with the same two ends. At most $q-1$ paths occur above $X$, so at
most $q$ festoons are active. Each contributes at most four hyperlinks.

Finally let $B_i$ consist of the arcs $a_v$ whose paths lost an edge
when residue $i$ was erased. These $q$ sets are disjoint. Choosing
a minimum-weight one gives $w(B_i)\le w(F)/q\le\eta w(F)$, as required.
\end{proof}

\begin{proposition}[Thin optimization]\label{prop:oracle}
For a special tree $F$, nonnegative rational arc weights $w$, and
an explicit list $\calA$ of hyperlinks of nonnegative rational cost,
one can compute
\begin{equation}\label{eq:oracle}
 \max_{\substack{Z\subseteq\calA\\Z\ \alpha\text{-thin}}}
          \{w(\drop_F(Z))-d(Z)\}
\end{equation}
and a maximizing family in polynomial time for fixed $\alpha$.
\end{proposition}

Hathcock and Zlatin prove the optimization result for bounded-size
hyperlinks \cite[Theorem~C.1]{HZ26}. Appendix~\ref{app:dp} gives an
explicit implementation for a listed family. It charges each hyperlink
at one leaf of an interval tree and accounts for each local root when
its component leaves the boundary.

\section{Local search and the approximation guarantee}\label{sec:algorithm}

\subsection{Potential and gain}
Set $h(0)=0$, $h(1)=1$, and $h(2)=3/2$. At iteration boundaries
define the potential $\Phi$ and arc weights $\cost$ by
\begin{equation}\label{eq:potential}
 \Phi=\sum_{q\in Q}h(|W_q|)c_q,\qquad
 \cost(a)=\sum_{q:\,a\in W_q}\frac{c_q}{|W_q|}.
\end{equation}
These are the harmonic potential and witness weights of
\cite{TZcap,HZ26}, applied to paid copies. Summing by copies gives
\begin{equation}\label{eq:account}
       \cost(F)=C(Q),\qquad c(S(Q))\le C(Q)\le\Phi\le\tfrac32 C(Q).
\end{equation}
For a family $Z$ with realizations $T_A$, define its \emph{gain} as
\begin{equation}\label{eq:gain}
             g_F(Z)=\cost(\drop_F(Z))-\tfrac32 d(Z).
\end{equation}

\begin{lemma}\label{lem:gain}
An exchange with $Z$ followed by joint normalization decreases the
potential by at least $g_F(Z)$.
\end{lemma}
\begin{proof}
If an old copy has $j\in\{1,2\}$ witnesses and loses $s$ of them,
then $h(j)-h(j-s)\ge s/j$. Summing the savings over old copies
gives at least $\cost(\drop_F(Z))$. Each new copy has at most two
witnesses, so the new copies add at most $\tfrac32d(Z)$.
By Theorem~\ref{thm:normalize}, normalization cannot increase
the resulting potential.
\end{proof}

\subsection{The algorithm}
For a rational parameter $0<\eps\le1$ take
\begin{equation}\label{eq:params}
 \eta=\zeta=\theta=\eps/10,\qquad
 \gamma=2^{\lceil1/\zeta\rceil},\qquad
 \alpha=4\lceil1/\eta\rceil .
\end{equation}
Fix an order on the input vertices and edges and break ties lexicographically.
To maximize~\eqref{eq:gain}, use $w=(2/3)\cost$ in
Proposition~\ref{prop:oracle}. Its objective is then $(2/3)g_F(Z)$.

\Needspace{14\baselineskip}
\medskip
\hrule height .65pt
\smallskip
\algtitle{Local search for Steiner ring augmentation}\label{alg:search}
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em,itemsep=3pt]
 \item Return $\varnothing$ if $|R|\le1$. Test feasibility and
 report infeasibility if the test fails.
 \item Build $\calA$ and its realizations by Proposition~\ref{prop:restricted}.
 Initialize $(F,Q,\supp)$ by Proposition~\ref{prop:init}.
 \item Compute $\Phi$ and $\cost$ from~\eqref{eq:potential}.
 If $\Phi=0$, return $S(Q)$. Otherwise find an $\alpha$-thin
 $Z\subseteq\calA$ maximizing $g_F(Z)$, allowing the empty family.
 \item If $g_F(Z)\le\theta\Phi/N$, return $S(Q)$.
 \item Compute $\drop_F(Z)$ and all local roots in the current tree.
 Assign fresh copies to the trees $T_A$ for $A\in Z$ and form
 \eqref{eq:exchange}. Apply Theorem~\ref{thm:normalize}, remove
 copies with no witnesses, and go to step~3.
\end{enumerate}
\smallskip
\hrule height .4pt
\medskip

The candidate list and the initial tree depend only on the input
and $\eps$. The comparison forest in Proposition~\ref{prop:restricted}
and the partitions in Proposition~\ref{prop:decomp} are used solely
in the analysis. The optimizer receives the current tree, its weights,
and the fixed list of realizations.

Theorem~\ref{thm:normalize} applies to every candidate exchange.
All tree arcs retain finite prices. Each new Euler arc comes from a
link walk, and shortening and splicing preserve finiteness by price
closure. Each returned set is feasible by~\eqref{eq:cert}.

\subsection{A bound independent of the number of candidates}
The decomposition may have many more parts than the current tree
has arcs. Its guarantee for individual arcs allows us to keep just
one part per arc, which yields the stopping threshold in step~4.

\begin{lemma}\label{lem:representatives}
At every iteration there is a family $\calJ$ of at most $N$
pairwise disjoint $\alpha$-thin subsets of $\calA$ satisfying
\begin{equation}\label{eq:good}
  \sum_{Z\in\calJ}g_F(Z)
     \ge (1-\eta)C(Q)-\tfrac32(1+\zeta)\OPT .
\end{equation}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:decomp} to the comparison family $O$
from Proposition~\ref{prop:restricted}, with $w=\cost$.
For each $a\in F\setminus B$, select one part $Z$ whose deletion
set contains $a$. Let $\calJ$ consist of the distinct selected parts.
Then $|\calJ|\le |F|=N$. Nonnegativity and~\eqref{eq:decomp} imply
\[
 \sum_{Z\in\calJ}\cost(\drop_F(Z))
    \ge \cost(F\setminus B)\ge(1-\eta)C(Q).
\]
The parts are disjoint, so $\sum_{Z\in\calJ}d(Z)\le d(O)$.
Using~\eqref{eq:restricted} in~\eqref{eq:gain} proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By~\eqref{eq:init}, the initial potential is at most $2\OPT$.
At each iteration we have $\Phi\ge c(S(Q))\ge\OPT$.
For $\OPT=0$ the algorithm returns immediately.
Otherwise each accepted move decreases $\Phi$ by more than
$\theta\OPT/N$ by Lemma~\ref{lem:gain}. If there are $j$ moves, then
\[
           j\theta\OPT/N\le\Phi_0-\Phi_j\le\OPT .
\]
This gives $j\le N/\theta=10N/\eps$.

At termination let $G$ be the maximum gain. The empty family gives
$G\ge0$. Lemma~\ref{lem:representatives} and the stopping rule yield
\begin{align*}
 (1-\eta)C(Q)-\tfrac32(1+\zeta)\OPT
   &\le \sum_{Z\in\calJ}g_F(Z)\\
   &\le NG\le\theta\Phi\le\tfrac32\theta C(Q).
\end{align*}
Consequently,
\begin{equation}\label{eq:ratio}
 \begin{aligned}
 c(S(Q))\le C(Q)
 &\le \frac{\tfrac32(1+\zeta)}{1-\eta-\tfrac32\theta}\OPT
   =\frac{\tfrac32(1+\eps/10)}{1-\eps/4}\OPT\\
 &=\left(\frac32+\frac{21\eps}{40(1-\eps/4)}\right)\OPT
   \le \left(\frac32+\frac7{10}\eps\right)\OPT .
 \end{aligned}
\end{equation}

It remains to bound the bit complexity. Put $M=|\calA|$.
The initial state has at most $N(m-1)(n-1)$ copies. Each iteration
creates at most $M(n-1)$ more. There are at most $N+\gamma M$ arcs
in~\eqref{eq:exchange}. During normalization each copy occurs in at
most two supports, and the sets of original arc identities remain
disjoint. Thus the incidence lists and the predecessor records have
polynomial size. The subroutines in Section~\ref{sec:tools} run in
polynomial time for fixed $\eps$.

Let $D$ be the product of the input cost denominators. Its bit length
is at most the sum of their bit lengths. Finite distances and tree costs
are sums of input costs. The potentials, arc weights, and scaled objective
values have a common denominator $6D$. The stopping test also uses
$N$ and the fixed rational $\theta$. All sums have polynomially many
terms of polynomial bit length. This gives polynomial running time
in the input length. For any prescribed real tolerance $\eps_0>0$,
run the algorithm with a fixed rational
$0<\eps\le\min\{1,\eps_0\}$.
\end{proof}

\subsection{Inexact gain maximization}
The analysis also gives an error tolerance for the exchange search.
Suppose a routine returns a family of gain
$\widehat G\ge\max\{0,\beta G-\xi\Phi/N\}$, where $G$ is the maximum
thin gain, $0<\beta\le1$, and $\xi\ge0$. If we stop when
$\widehat G\le\theta\Phi/N$, then $NG\le(\theta+\xi)\Phi/\beta$.
Substituting this bound above gives
\[
 c(S(Q))\le
 \frac{\tfrac32(1+\zeta)}
 {1-\eta-\tfrac32(\theta+\xi)/\beta}\OPT
\]
whenever the denominator is positive. With $\eta=\zeta=\eps/10$
and $\theta=\xi=\beta\eps/20$ this gives~\eqref{eq:ratio}.
One may also try inexpensive exchanges first. Accepting
any gain above the original threshold and invoking the exact thin
optimizer whenever this search fails retains the original guarantee.

\section{An asymptotically tight family}\label{sec:tight}

Fix an integer $t\ge5$ and put $\lambda=3/2-1/t$.
Start with a ring on $U=R=\{0,\ldots,t-1\}$ in cyclic order.
For $1\le i<t$ add a link $p_i=\{i-1,i\}$ of cost $\lambda$,
parallel to the corresponding ring edge. Add one vertex $s$ outside
the ring and a spoke $e_i=\{i,s\}$ of cost one for every $0\le i<t$.
These are all the links. The path and the star in Figure~\ref{fig:star}
are both feasible. We show that the path minimizes the initial price
and the star minimizes the augmentation cost.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\foreach \shiftx/\mode in {0/0,6.7/1}{
 \begin{scope}[xshift=\shiftx cm]
  \foreach \j in {0,...,6}
     \coordinate (p\j) at ({90+360*\j/7}:1.75);
  \draw[black!55,semithick] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--(p6)--cycle;
  \ifnum\mode=0
    \foreach \j [evaluate=\j as \nextj using int(\j+1)] in {0,...,5}
       \draw[pathlink] (p\j) to[bend right=26] (p\nextj);
    \node[font=\small] at (0,-2.28) {Path of cost $(t-1)\lambda$};
  \else
    \foreach \j in {0,...,6} \draw[spoke] (0,0)--(p\j);
    \node[font=\small] at (0,-2.28) {Star of cost $t$};
  \fi
  \foreach \j in {0,...,6} \node[pt] at (p\j) {$\j$};
  \node[pt,rectangle,rounded corners=1.2pt] at (0,0) {$s$};
 \end{scope}
}
\end{tikzpicture}
\caption{Two augmentations for $t=7$. Thin edges form the ring.
The path minimizes the initial directed price. The star minimizes
the cost of the selected links.}
\label{fig:star}
\end{figure}

\subsection{The exact cost of covering assigned cuts}
First use $r=0$ and $e^\circ=\{t-1,0\}$. Every finite arc price between
distinct terminals is at least $\lambda$. Indeed, a link path using
only spokes costs at least two, and both closure operations preserve
the lower bound. The chain $F=\{(i-1,i):1\le i<t\}$ is special
and has price $(t-1)\lambda$. Only an orientation of a single $p_i$
can have price exactly $\lambda$, since consecutive vertices admit
no strict shortening in this order. Each suffix $[i,t-1]$ needs
an entering arc. Thus $F$ is the unique minimum-price special tree
for this choice of root and cut edge. Each arc has weight $\lambda$.

For $B\subseteq\{1,\ldots,t-1\}$, let $K(B)$ be the minimum cost of
a link set crossing every lift of every interval assigned to an arc
whose head is in $B$. In the chain, these are exactly the intervals
whose left endpoint belongs to $B$.

\begin{lemma}\label{lem:price}
For $b=|B|$ we have
\begin{equation}\label{eq:price}
                    K(B)=\min\{\lambda b,b+1\}.
\end{equation}
\end{lemma}
\begin{proof}
Buying $p_i$ for $i\in B$ attains the first bound. Buying $e_0$
and the spokes $e_i$ with $i\in B$ attains the second.

Let $S$ be a link set meeting the requirement. If $S$ has no spoke,
the suffix $[i,t-1]$ forces $p_i\in S$ for every $i\in B$.
Suppose $S$ contains a spoke. For each component $J$ of $(V,S)$
meeting the ring, put $A_J=V(J)\cap U$ and $v=\min A_J$.
We claim that $v\notin B$. This is immediate for $v=0$.
If $v>0$ and $s\notin V(J)$, then $A_J$ is a consecutive interval.
Its lift excluding $s$ has no crossing link in $S$.
If $v>0$ and $s\in V(J)$, take instead the lift of $[v,t-1]$
that includes $s$. All selected spokes lie inside it, and $p_v$
is absent by minimality of $v$. This lift also has no crossing
link. Both intervals start at $v$, proving the claim.

Thus $J$ contains at most $|A_J|-1$ targets from $B$ and uses at
least $|A_J|-1$ links. The component containing $s$ uses at least
$|A_J|$ links. Summing gives at least $b+1$ links, each of cost
at least one.
\end{proof}

Taking $B=R\setminus\{0\}$ yields $\OPT=t$, since $(t-1)\lambda>t$
for $t\ge5$. For any exchange $Z$, let $B$ be the heads of
$\drop_F(Z)$. The union of the realizations meets the requirement
defining $K(B)$, and its cost is at most $d(Z)$. Hence
\begin{equation}\label{eq:nogain}
        g_F(Z)=\lambda b-\tfrac32d(Z)
          \le \lambda b-\tfrac32K(B)\le -b/t .
\end{equation}
The empty exchange attains zero. Enlarging the search to all
hyperlinks and all families leaves this maximum unchanged.

\subsection{A lower bound on the potential of every state}
The next lemma allows both the special tree and all supports
to change. It explains why optimizing the potential after an
exchange encounters the same example.

\begin{lemma}\label{lem:trap}
For any root and incident cut edge, every state on this instance
satisfies
\begin{equation}\label{eq:trap}
  \Phi\ge(t-1)\lambda,\qquad
  S(Q)\cap\{e_0,\ldots,e_{t-1}\}\ne\varnothing
       \ \Longrightarrow\ \Phi>(t-1)\lambda .
\end{equation}
\end{lemma}
\begin{proof}
Every arc enters the singleton of its head and therefore has
nonempty support. A single spoke cannot support an arc by itself.
Put $s$ on the same side of the singleton cut as the ring endpoint
of the spoke. The spoke then fails to cross that lift.

A given copy of $p_i$ can be the sole support of at most one arc.
The singleton of the head forces the head to be an endpoint of
$p_i$. If one endpoint is the root, only the other can be a head,
and it has one incoming arc. Otherwise the endpoints are consecutive
in the cut order. If the tail lay outside their two-point interval,
the arc would enter this interval while $p_i$ would not cross it.
The tail must therefore be the other endpoint. The tree cannot
contain both orientations.

Distribute the potential of each copy among its incident arcs.
A path copy that is the sole support of an arc gives $\lambda$ to
that arc and $\lambda/2$ to its other witness, if any. All other
path copies give $\lambda/2$ per witness. Each spoke copy gives
$3/4$ per witness. These payments fit the budget $h(|W_q|)c_q$
because each copy has one or two witnesses.

An arc supported by one copy receives $\lambda$. Every other arc
receives at least $2(\lambda/2)=\lambda$. If a spoke is present,
one arc receives strictly more, since $3/4>\lambda/2$.
Summing over the $t-1$ arcs proves~\eqref{eq:trap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tight}]
Fix any root and incident cut edge. The lower bound $\lambda$
on each finite terminal arc price still holds. Orient the path
of the $p_i$ away from the root. Applying Lemma~\ref{lem:shorten}
and price closure yields a special tree of price at most
$(t-1)\lambda$. Consequently every minimum-price initialization
with private copies has $\Phi_0=(t-1)\lambda$.

By Lemma~\ref{lem:trap}, no state of potential at most $\Phi_0$
can use a spoke. With only path links, each cut separating the
original suffix $[i,t-1]$ from its complement forces $p_i$.
Thus every such state selects the whole path, at the same actual
cost. A positive-gain exchange would contradict~\eqref{eq:trap}
by Lemma~\ref{lem:gain}. This proves the claim for all choices
of the root, cut edge, and initial minimizer.

To obtain a simple graph with $R\subsetneq U$, subdivide each ring
edge once and make every subdivision vertex a nonterminal incident
to no link. Each $p_i$ is now a chord. Projecting dangerous intervals
onto $R$ gives exactly the old nonempty intervals avoiding the root.
For a fixed side of $s$, the links crossing a lift depend only on
this projection. The feasible augmentations and all certificates
on terminal arcs are therefore unchanged. In the completion, no
finite arc between distinct vertices can have a subdivision vertex
as its head. Indeed, the initial distances to that vertex are
infinite, and a shortening changes only the tail. Hence a directed
path between terminals cannot use a subdivision vertex internally.
All terminal prices remain unchanged.

The cost ratio on either version is
\[
       \frac{(t-1)\lambda}{t}
       =\left(\frac32-\frac1t\right)\left(1-\frac1t\right)
       =\frac32-\frac{5}{2t}+\frac1{t^2} .\qedhere
\]
\end{proof}

Let $\mathfrak R(\eps)$ be the supremum of the cost ratio of
\alg{} on feasible instances with $\OPT>0$ for fixed rational
$0<\eps\le1$. Taking $t\to\infty$ at fixed $\eps$ and
using~\eqref{eq:ratio} gives
\[
     \frac32\le\mathfrak R(\eps)\le\frac32+\frac7{10}\eps,
       \qquad
     \lim_{\eps\downarrow0}\mathfrak R(\eps)=\frac32 .
\]
The example also applies to any sequence of states starting
from the same initialization and keeping the potential
nonincreasing, even if the supports are reassigned at every step.
Can a local search that accounts directly for the cost of the union
of the selected links achieve a ratio below $3/2$?

\appendix
\section{Optimizing over thin families}\label{app:dp}

We prove Proposition~\ref{prop:oracle}. The dynamic program keeps
the full identity of each hyperlink crossing an interval boundary.
Two features of the objective require care. A hyperlink can occur in
both children but must be charged once. Also, the incoming arc of
a local root may become deletable when two components merge.

\subsection{Where to count costs and weights}
Put $J_0=U\setminus\{r\}$. Every maximal laminar subfamily of
$\calI$ contains $J_0$ and the singletons. The maximal proper
members inside a nonsingleton member partition it into two adjacent
intervals. Indeed, the singletons ensure they cover it, and if
there were at least three children, two adjacent ones could be
combined. Conversely a full binary interval tree with singleton
leaves is maximal, since any interval meeting both children and
compatible with both must contain them. Thus $\alpha$-thinness
amounts to the existence of such a tree with at most $\alpha$
selected hyperlinks crossing each node interval.

Put $\omega(v)=w(a_v)$ for $v\in R\setminus\{r\}$ and
$\omega(v)=0$ for all other $v\in U$. For a hyperlink $A$,
charge its cost at the vertex $b(A)=\min(A\setminus\{r\})$.
Write $V(Y)=\bigcup_{A\in Y}A$ for a hyperlink family $Y$.
For each component $K$ of $\Gamma(Y)$ define
\[
   \pi(K)=\omega(w_K)\ind\{w_K\in U_K\}.
\]
The component sets $U_K$ are disjoint. Lemma~\ref{lem:drop} gives
\begin{equation}\label{eq:revenue}
 w(\drop_F(Y))-d(Y)
   =\sum_{v\in V(Y)}\omega(v)-\sum_{A\in Y}d(A)-\sum_{K}\pi(K).
\end{equation}
In particular, a component with no terminal has zero penalty.

\subsection{States}
A partial solution for an interval $J\subseteq J_0$ is a family
$Y\subseteq\calA$ in which every member meets $J$.
Each member retains its full vertex set.
We require a full binary interval tree on $J$ in which at most
$\alpha$ members of $Y$ cover each node interval, including leaves.
The boundary is
\[
             B_J(Y)=\{A\in Y:A\setminus J\ne\varnothing\}.
\]
Call a component of $\Gamma(Y)$ \emph{open} if it contains a boundary
member, and \emph{closed} otherwise. A closed component cannot
intersect any hyperlink disjoint from $J$, since its members lie
entirely inside $J$.

A state specifies $J$, the set $B_J(Y)$, and, for
each open component $K$, the tuple
\begin{equation}\label{eq:state}
 \left(K\cap B_J(Y),\quad \ell_K=\min U_K,\quad h_K=\max U_K,\quad
         \xi_K=\ind\{\loc(U_K)\in U_K\}\right).
\end{equation}
The first entries partition the boundary. The extreme points determine
the local root by Lemma~\ref{lem:rho}. For each state store a
maximizing choice and the largest value of
\begin{equation}\label{eq:partial}
     \sum_{v\in J\cap V(Y)}\omega(v)
      -\sum_{\substack{A\in Y\\ b(A)\in J}}d(A)
      -\sum_{K\text{ closed}}\pi(K)
\end{equation}
among its partial solutions. Unreachable states have value $-\infty$.

\subsection{Recurrence}
At a leaf $J=\{v\}$, enumerate all choices of at most $\alpha$
hyperlinks containing $v$. Each has at least two vertices and thus
crosses the boundary. A nonempty choice has one open component and
earns $\omega(v)$ once. Subtract the cost of each chosen hyperlink
with $b(A)=v$. The empty choice has value zero.

For a larger interval, enumerate its splits into two adjacent
intervals $J_1,J_2$ and pairs of child states with boundaries
$B_1,B_2$. Require
\begin{equation}\label{eq:compatible}
   \{A\in B_1:A\cap J_2\ne\varnothing\}
   =\{A\in B_2:A\cap J_1\ne\varnothing\}.
\end{equation}
This makes both children agree on every hyperlink meeting both.
The parent boundary is
\[
       B=\{A\in B_1\cup B_2:A\setminus J\ne\varnothing\}.
\]
Discard the pair if $|B|>\alpha$.

Build an auxiliary graph on the open components of the two
children. Join two components if their boundary blocks share a
hyperlink or contain intersecting hyperlinks. For each connected
group of components, indexed by $i$, compute
\begin{equation}\label{eq:merge}
 \begin{gathered}
   \ell=\min_i\ell_i,\qquad h=\max_i h_i,\qquad u=\loc(\{\ell,h\}),\\
   \xi=\bigvee_i\bigl(\xi_i\land[\loc(\{\ell_i,h_i\})=u]\bigr).
 \end{gathered}
\end{equation}
The flag formula follows from~\eqref{eq:bit}. For a group that
still meets $B$, intersect its combined boundary block with $B$
and store the new extremes and flag. For a group with no member
left in $B$, subtract $\xi\omega(u)$ as it closes. The candidate
parent value is therefore
\begin{equation}\label{eq:mergevalue}
     \DP_1+\DP_2-\sum_{\text{newly closed groups}}\xi\omega(u).
\end{equation}
Take the maximum over compatible pairs and splits.

\subsection{Correctness and running time}
For two compatible partial solutions, the restriction of their union
to hyperlinks meeting either child recovers that child's solution
by~\eqref{eq:compatible}. Consider two hyperlinks from opposite
children, each occurring in only one child. If either lies entirely
inside its child, the other misses that interval and cannot intersect
it. Otherwise both are in the child boundaries. A hyperlink meeting
both children occurs in both boundaries, and its intersections
within a child are already recorded by that child's partition.
Contracting the connected components within each child now
leaves precisely the joins in the auxiliary graph. Conversely, every
auxiliary edge represents a shared identity or an actual intersection.
The resulting groups are exactly the new components formed from
open child components.
Closed components remain closed. Moreover, every descendant
interval of either child meets exactly the same selected hyperlinks
after the union as before it. Its crossing count is therefore unchanged.
The test $|B|\le\alpha$ checks the only new node of the interval tree.

Every touched vertex and every designated vertex in $J$ belongs to
exactly one child. The only new terms in~\eqref{eq:partial} are the
penalties for newly closed groups. This proves~\eqref{eq:mergevalue}.
Conversely, any admissible solution on $J$ induces a compatible pair
at the root split of its interval tree. Replacing either child by
an optimum for its state preserves the parent state and the new
penalties. Induction on $|J|$ proves the table invariant.

At $J_0$ each remaining open component contains $r$ and hence has
local root $r$, of weight zero. Every designated vertex lies in $J_0$.
Every hyperlink meets $J_0$, including each hyperlink containing $r$.
The maximum at the root is therefore~\eqref{eq:oracle}, by
\eqref{eq:revenue}. Backtracking takes unions by hyperlink identity.

With $M=|\calA|$, the number of states is at most
\[
 O\bigl(m^2(M+1)^\alpha\Bell(\alpha)(2m^2)^\alpha\bigr),
\]
where $\Bell(\alpha)$ is the number of partitions of an $\alpha$-element
set. The factors count intervals, boundary sets, partitions, and
the two extremes and bit per block. Even checking all pairs of
states takes polynomial time for fixed $\alpha$. This proves
Proposition~\ref{prop:oracle}.

\begin{example}\label{ex:penalty}
Let $F$ be the chain $0\to1\to2\to3$ with arc weights $9,3,5$
in order. Select just $\{1,2\}$ of cost one. Leaves $1$ and $2$
contribute $9+3-1=11$. At $[1,2]$ the component closes with local
root $1$. The penalty of $9$ leaves value $2$, as only the arc
$(1,2)$ is deleted.
\end{example}

\begin{example}[Why the membership bit matters]\label{ex:flag}
Let $0<1<2<3$ all be terminals, with arcs $(0,2),(2,1),(2,3)$.
On $J=[1,2]$, compare the partial families $\{\{1,3\}\}$ and
$\{\{1,3\},\{1,2\}\}$ for $\alpha=2$. Both have boundary
$\{\{1,3\}\}$ and extremes $1,3$. Both have local root $2$, but
only the second contains it. When we adjoin the leaf $3$ with
$\{1,3\}$, the two closing penalties are $0$ and $\omega(2)$.
For $0<d(\{1,2\})<\omega(2)$ the second partial value is higher,
whereas the first completed value is higher. Retaining only the
better partial value without the bit loses this distinction.
\end{example}

\section{An exchange with disconnected support}\label{app:example}

Take the ring in the order $0<1<2<3<4$, root it at $0$, and let
$R=\{0,1,3,4\}$. There are two off-ring vertices $s,t$.
The links $03$ and $34$ cost four and three, respectively.
The five remaining links
\[
                         1s,\quad 3s,\quad 0t,\quad 2t,\quad 4t
\]
cost one each. The link $34$ and the ring edge $34$ are distinct.
In the special tree $F=\{(0,3),(3,1),(3,4)\}$, support the arcs by
the link $03$, the path $3s1$, and the link $34$, respectively.
Give each use its own copy. Then $C(Q)=\Phi=9$.

Choose $A=\{0,2,4\}$ and $B=\{1,3\}$. Their vertices alternate,
so they form one component with local root $0$.
Equation~\eqref{eq:blocks} deletes all three old arcs. Realize
$A$ by the star at $t$ and $B$ by the star at $s$.
Write $p_i$ for the new copy of $it$ and $q_i$ for the new copy
of $is$. In particular $q_1,q_3$ are fresh copies of links also
used in the old tree.

Take the Euler cycles $0\to2\to4\to0$ and $1\to3\to1$.
Shortening $(2,4)$ to $(3,4)$ and $(3,1)$ to $(2,1)$ joins them into
\[
                     0\to2\to1\to3\to4\to0 .
\]
Delete $(4,0)$ and splice the two arcs at the nonterminal $2$.
The result is a special tree with the following supports.
\smallskip
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Arc & Construction & Support\\
\midrule
$(0,1)$ & Splice $(0,2)$ and $(2,1)$ & $\{p_0,p_2,q_1,q_3\}$\\
$(1,3)$ & Retain the arc of the second cycle & $\{q_1,q_3\}$\\
$(3,4)$ & Shorten $(2,4)$ & $\{p_2,p_4\}$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
The witness counts of $(p_0,p_2,p_4,q_1,q_3)$ are $(1,2,1,2,2)$.
The resulting cost is five and the potential is $13/2$.
The potential decrease $5/2$ exceeds the gain $9-(3/2)5=3/2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.18cm,y=1cm]
  \draw[rounded corners=6pt,fill=ink!5,dashed,draw=ink!75]
     (1.17,-1.93) rectangle (6.83,.80);
  \node[font=\small,text=ink] at (5.18,.50) {$X=\{1,2,3,s\}$};
  \foreach \i in {0,...,4} \coordinate (p\i) at ({2*\i},0);
  \draw[black!65] (p0)--(p1)--(p2)--(p3)--(p4);
  \draw[black!55,dotted] (p0) to[bend left=28] node[above,font=\small] {$e^\circ$} (p4);
  \coordinate (s) at (3.55,-1.34);
  \coordinate (t) at (4.43,-2.68);
  \draw[pathlink] (p1)--node[midway,below left] {$q_1$}(s)
                         --node[pos=.66,below right] {$q_3$}(p3);
  \draw[spoke] (p0) to[bend right=16] node[pos=.53,below left,yshift=-4pt] {$p_0$} (t);
  \draw[spoke] (p4) to[bend left=16] node[pos=.54,below right,yshift=-4pt] {$p_4$} (t);
  \draw[draw=rust,very thick,preaction={draw=white,line width=3.5pt}] (p2) to[bend left=19] node[pos=.53,right] {$p_2$} (t);
  \node[pt,rectangle,rounded corners=1pt] at (s) {$s$};
  \node[pt,rectangle,rounded corners=1pt] at (t) {$t$};
  \foreach \i in {0,1,3,4} \node[pt] (n\i) at (p\i) {$\i$};
  \node[aux] at (p2) {$2$};
  \draw[arr,ink,thick] (n0) to[bend left=35] (n1);
\end{tikzpicture}
\caption{The arc $(0,1)$ enters $[1,3]$. Its support has two
components. The link $p_2$ crosses the displayed lift $X$.
The two paths in the support are $0t2$ and $1s3$.}
\label{fig:lift}
\end{figure}

For the arc $(0,1)$ the support connects $0$ to $2$ and $1$ to
$3$ in separate components. Every interval entered by $(0,1)$
starts at $1$. If it omits $3$, the path $1s3$ crosses every lift.
If it contains $3$, it also contains $2$, and the path $0t2$ crosses
every lift. This verifies the certificate directly.

The five unit links are optimal. The cuts with shores $\{1\}$ and
$\{1,s\}$ force $1s$ and $3s$, respectively. Selecting either
$03$ or $34$ costs at least three more. In their absence, the
singletons $\{0\},\{4\}$ and the cut in Figure~\ref{fig:lift}
force $0t,4t,2t$, respectively.

\clearpage
\section{Formal verification and finite checks}\label{app:checks}

\subsection{Lean development}
The Lean sources, proof objects, tests, and replay instructions are
available on GitHub at
\href{https://github.com/taozi7/steiner-ring-augmentation/tree/d3641c9aa45cfbb48ec04a0b550bdf498464fb86}{\texttt{taozi7/steiner-ring-augmentation}}
(commit \href{https://github.com/taozi7/steiner-ring-augmentation/tree/d3641c9aa45cfbb48ec04a0b550bdf498464fb86}{\texttt{d3641c9aa45c}}).

The partial formalization comprises 225 machine-checked theorems and
lemmas in 32 modules for Lean~3.51.1~\cite{Lean}. We rebuilt the
modules, imported them at trust level zero, and replayed their joint
proof export with the standalone checker. The export uses propositional
extensionality, classical choice, and quotient soundness.

The main statement, \texttt{conditional\_ring\_search} in
\texttt{Ring.lean}, works with the costs of the selected physical links
and all lifts of the dangerous intervals. Given a feasible instance
with $N>0$, $0<\eps\le1$, and the construction data specified by
\texttt{build}, it proves that the search first stops after at most
$10N/\eps$ exchanges. The output covers every lift and costs at most
$(3/2+7\eps/10)\OPT$.

The proof includes the deletion rule, support propagation, and the
construction of the new tree from ordered groups of tour segments.
It also checks the weighted averaging step, the potential calculation,
and the stopping bound. For the family in Section~\ref{sec:tight},
a separate development proves the exact covering cost, the potential
barrier for supported states, and convergence of the ratio to $3/2$.

The hypothesis \texttt{build} supplies the initialization, comparison
pieces, residue partitions, and tour and state data. Its quantifiers
allow dependence on an optimum. Sections~\ref{sec:normalization}--%
\ref{sec:algorithm} give the uniform construction and separate the
algorithm from the comparison solution. The full table optimality
proof, the running time analysis, the transfer to edge-disjoint paths,
and the general reduction to a ring remain mathematical arguments.
The repository file \texttt{SCOPE.md} lists the hypotheses by result.

\subsection{Symbolic and finite tests}
The script \texttt{formal.py} checks 55 implications with
Z3~4.13.3~\cite{Z3}. In every case the premises are satisfiable
and their conjunction with the negated conclusion is unsatisfiable.
Five controls with weakened premises admit counterexamples.
The repository includes all 60 formulas in SMT-LIB format.

Table~\ref{tab:checks} summarizes the finite tests. In the normalization
suite, $8{,}773$ cases have multiple intersection components. In $492$
cases the realizations are stars and the test checks all placements
of the centers. The optimization tests compare the value and a
maximizing family with direct enumeration of subsets and binary trees.

\begin{table}[!htbp]
\caption{Finite tests. The last three rows use an independent implementation.}
\label{tab:checks}
\centering\small
\begin{tabular}{@{}llr@{}}
\toprule
Quantity & Test & Count\\
\midrule
Initial price & All parent assignments, $2\le k\le7$ & 300 tables\\
Tight family & Roots, orders, and subdivisions & 140 choices\\
Normalization & Coverage, supports, and tree structure & 96,854 cases\\
Thin optimization & Exhaustive comparison in 344 instances & 72,148 subsets\\
Equation~\eqref{eq:price} & All link sets for 491 targets, $5\le t\le9$ & 174,592 sets\\
\midrule
Cycle merger & All legal choices on alternating cycles & 8,583 swaps\\
Decomposition & All residues for $q\in\{1,2,3\}$ & 174,024 partitions\\
Boundary states & Direct component reconstruction & 144,335 merges\\
\bottomrule
\end{tabular}
\end{table}

The script \texttt{adversarial.py} tests disjoint alternating cycles
on up to eight vertices. On four vertices it enumerates all families,
terminal sets of size at least two containing the fixed root, and
special trees. It also tests larger instances. For each part it
checks every interval compatible with the nonroot spans.
Example~\ref{ex:flag} serves as a negative control.

\clearpage
\section*{AI assistance and provenance}
The author used OpenAI Codex to develop the arguments, draft and
revise the text, write Lean proofs, and implement the finite tests.
The starting materials were a preliminary draft and the work of
Hathcock and Zlatin~\cite{HZ26}. The author directed the analysis
towards general terminal sets and asymptotic tightness. For this
revision, Codex (GPT-6, OpenAI) was asked to seek counterexamples
to the normalization, decomposition, and optimization arguments
and to compare the mathematical claims with the formal statements.

\end{document}